\documentclass[11pt]{article}
\usepackage[a4paper,top=21mm,bottom=21mm,left=23mm,right=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Sharp local coin discrimination with three states and four-state survival engines}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{24 December 2026. Public research draft, Revision 5}
\begin{document}
\maketitle
\begin{abstract}
An observer receives \(n\) independent signs from one of two
Bernoulli laws with biases \(\pm c/\sqrt n\), has three states and a
free input-independent clock, and reports one terminal bit.
The maximum total variation is \((1+o(1))c\log_2(n)/\sqrt n\).
The upper bound includes arbitrary time-dependent stochastic
transitions. We reduce the exact finite-bias optimization to
ordered maps and use the determinant of the two live backward
states to bound the memory of conditional derivatives. Survival
weighting and a concave two-anchor sensitivity envelope retain
the leading constant, including through deterministic resets. At the nonlocal critical scaling \(d\log_2 n\to\tau\in(0,\infty)\), the unrestricted optimum converges to \(\tanh\tau\). A two-world curved invariant gives a simultaneous comparison that the local differential envelope cannot provide.
We also determine the exact response in a specified four-state class
of paid, variable-length challenges that evaluate non-unanimity of all
their subblocks. With \(d(\log_2 n)^2\to\tau\), its optimum tends to
\(\tanh((\ln 2)\tau/4)\). We then remove the group restriction, proving the same sharp curve for arbitrary two-live-state survival engines within paid four-state target/reset challenges. We further prove the same sharp coefficient for arbitrary three-state internal tests in each protected-target reset challenge, including recycling previously failed states: rare-event sensitivity follows from survival weighting and ordering a linearized derivative objective. The unrestricted four-state optimum is outside the scope of this manuscript.
\end{abstract}
\section{Experiment and result}
Let observations \(X_1,\ldots,X_n\) take values in \(\{-1,1\}\)
with \(\Pr_t(X_i=1)=(1+t)/2\). There is one fixed initial state,
and a transition depending on just the current state, sign,
and slot, with at most three states at every slot. A single
terminal bit, possibly randomized, is read; the clock has no
input-dependent state. There is no stopping benefit or side
record. All observations count, including ignored slots.
Write \(A_n(d)\) for the optimal terminal total variation
between \(t=d\) and \(t=-d\).
Previous work determines the logarithmic order for constant
width read-once branching programs \cite{steinberger}; here
the question is the leading coefficient in this symmetric
local experiment, not the order or any broader computational model.

\begin{theorem}
For each fixed \(c>0\), at \(d=c/\sqrt n\),
\[
 A_n(d)=(1+o(1))d\log_2 n.
\]
\end{theorem}

\section{An ordered optimum for the exact two-world objective}
Fix \(d\in(0,1)\). Randomized maps and terminal acceptance can be
pre-sampled, independently of the observations and their law,
so a deterministic maximizer of the oriented terminal difference
exists. Choose its orientation by complementing the bit if needed.
At a boundary, sort reachable states by likelihood ratio \(v/u\)
of their probabilities under \(+d\) and \(-d\); both are positive
on each reachable state. The next input multiplies this ratio by
a larger factor for \(+1\) than for \(-1\).
For a fixed suffix, assigning an incoming atom with probabilities
\((U,V)\) to destination \(j\) contributes
\(V a_j^+-U a_j^-\), where \(a_j^\pm\) are the acceptance
probabilities starting at that destination. Thus assign the atom
by the upper envelope of three affine functions of \(V/U\).
The maximizing segments are consecutive in the ratio order;
empty segments can be discarded and ties chosen consistently.
Group sums preserve the ratio order. Relabeling the suffix
costs nothing. Repeating from the first slot, keeping an optimal
suffix at each step, gives a global optimum in which transitions
are nondecreasing in both the current ordered state and the next
sign. Unreachable states can be extended monotonically.
A terminal upper tail is optimal in the ordered final likelihoods.

Use the two nested upper-tail probabilities \(p_1\le p_2\)
with anchors \(p_0=0,p_3=1\). A physical ordered slot has outputs
\[
 p_h^+=r p_{i_h}+\theta p_{j_h},\quad
 0\le i_h\le j_h\le3,\quad i_1\le i_2,\quad j_1\le j_2,
 \quad r=(1-t)/2,\quad\theta=(1+t)/2,\quad h=1,2.
\]
Every such slot is legal and its compiled indices are fixed
when \(t\) varies. The reduction is for the finite-bias optimum;
it does not assume that an optimizer at \(t=0\) is optimal at \(d\).

\section{Backward survival and local score estimates}
Backward from the terminal tail, write \(M_i=rD_-+\theta D_+\)
for the two-by-two substochastic live matrix of a physical slot.
Each \(D_\pm\) is the ordered deterministic live map; there are
also two columns \(a_i^0,a_i^1\) of probabilities going to the
absorbing anchors with values zero and one.
Let \(w_i=w_{i-1}M_i\), \(S_i=w_i\mathbf1\), \(u_i=w_i/S_i\)
when \(S_i>0\), with \(w_0\) the selected unit row and \(S_0=1\).
Write \(h_i^s=u_{i-1}a_i^s\), \(s=0,1\),
\(h_i=h_i^0+h_i^1\), so \(S_i=S_{i-1}(1-h_i)\).
Absolute anchor masses \(A_i^s=S_{i-1}h_i^s\) sum to at most one.
Stop at a full reset if it occurs. At an interior bias, zero
probability of a transition event is structural, since every
finite sign string has positive probability.

Delete identity slots from this analytic indexing only.
An ordered deterministic live map with rank two is necessarily
the identity. At a nonidentity slot with exactly one such
map, \(|\det(xI+(1-x)D)|=x^2+x(1-x)\operatorname{tr}D\le x\)
for \(x=r\) or \(\theta\); if neither is the identity, the absolute
mixed determinant is at most \(2r\theta\). Hence on \(|t|\le d\)
each active slot satisfies \(|\det M_i|\le q=(1+d)/2\).
Primes denote physical bias derivatives. The wedge
\(W_i=w_i\wedge w_i'\) obeys
\[
 W_i=(\det M_i)W_{i-1}+(w_{i-1}M_i)\wedge(w_{i-1}M_i'),
 \qquad (u_i)_2'=W_i/S_i^2.
\]
The forcing is uniformly bounded, and \(W_0=0\); consequently
\(|W_i|\lesssim1\). Separate the derivative of a normalized
mixture into contributions from the most recent \(k\) active
slots and the older ones. The old wedge is multiplied by
the intervening determinants, so the old contribution to
the next conditional anchor derivative is \(O(q^k/S_i^2)\).
This requires no lower bound on a normalized live coordinate.

For the recent derivative of an anchor hazard \(h\), start
the window with the incoming normalized mixture frozen and
write \(h=A/B\), with \(B\) the recent survival probability
and \(A\) the subsequent anchor-and-survival probability.
At incoming absolute survival \(S\), \(B\ge S\).
The one-coin likelihood score is bounded by \(1/(1-d)\),
has mean zero and variance \(1/(1-t^2)\); use the bounded sum
for \(A'\) and Cauchy--Schwarz for the unconditioned \(B'\).
This gives
\[
 |h'_{\rm recent}|\le h\{(k+1)/(1-d)+C\sqrt{k}/S\}.
\]
Bounding both logarithmic scores pointwise instead gives
\(C(k+1)h\). Either estimate holds if the window is truncated
at the beginning. Using \(k\) just large enough that \(q^k\le S^2 h\)
gives the coarse bound
\[
 |(h_i^s)'|\le C h_i^s[1+\log(1/(S_{i-1}^2h_i^s))].
\]
Using \(q^k\le S_i^2\) and the same argument with no final
anchor also gives \(|(u_i)_2'|\le C[1+\log(1/S_i)]\).
The latter yields \(S_i|(u_i)_2'|=O(1)\).

\section{Survival-weighted sharp sensitivity}
Put \(K=\log_2 n\) and \(\epsilon=\eta=K^{-1/8}\).
There is a number \(M_*=(1+o(1))K\), uniform in the clock
and in \(|t|\le d\), such that for \(0<h_i<1\)
\[
 |(h_i^s)'|\le
 M_*\frac{h_i^s}{h_i}(1-h_i)[-\log(1-h_i)]+E_i^s,
 \qquad \sum_{i,s}S_{i-1}E_i^s=o(K).
\]
At zero hazard take zero error; at full reset put the
derivative into the error.
For \(S\ge\epsilon\) and \(h_i\le\eta\), use
\(k=\lceil K+4\log_2 K\rceil\) recent slots.
The factor \(\sqrt k/\epsilon\) is \(o(K)\);
\(h/[(1-h)(-\log(1-h))]=1+O(\eta)\) for small \(h\).
The total weighted old error is \(O(nq^k/\epsilon)=o(1)\).
For \(S\ge\epsilon\), \(h_i>\eta\), take
\(k_0=\lceil4\log_2 K\rceil\) and charge all derivatives to
the error. Their recent weighted cost is \(O(\log K)\)
by the anchor mass bound. The older weighted cost is bounded
by \(Cq^{k_0}\epsilon^{-2}\eta^{-1}\sum_i S_{i-1}h_i=o(1)\).
Here \(dK\to0\) handles all base-two truncations.
For \(S<\epsilon\), the remaining total anchor mass is at most
\(\epsilon\). The coarse derivative bound above charges at
most \(C\sum A_i^s[1+2\log(1/A_i^s)]\), since \(A_i^s\le S\).
The entropy bound for at most \(2n\) terms gives
\(O(\epsilon[1+\log(2n/\epsilon)])=o(K)\).

Let \(F_i\) be the actual convex mixture with row \(u_i\) of
the forward tails at that boundary. Exact recursion gives
\(F_{i-1}=(1-h_i)F_i+h_i^1\).
Define the concave symmetric envelope
\(\psi(z)=z(1-\log(2z))\) on \(0<z\le1/2\),
\(\psi(1-z)=\psi(z)\), with value zero at the endpoints.
The pure down flow \(z'=-z,\ b'=-b+z\) preserves
\(0\le b\le\psi(z)\), and so does its reflected up flow.
For down on the left half the boundary forcing is equality;
the other case uses \(1-2z+\log(2z)\le0\), and reflection.
At a slot put \(\tau=-\log(1-h_i)\) and \(w=h_i^1/h_i\).
Differentiate the exact recursion in absolute values and insert
the hazard estimates. In units \(M_*\), the forcing term is
\((1-h_i)\tau[w(1-z)+(1-w)z]\), \(z=F_i\).
This is the convex combination with weights \(w,1-w\) of
the up and down flows for time \(\tau\); concavity of \(\psi\)
therefore transfers the envelope, apart from the errors.
More explicitly the positive excess above \(M_*\psi(F_{i-1})\)
is at most \(1-h_i\) times the corresponding excess at \(F_i\)
plus \(E_i^0+E_i^1\). A full reset has no initial contribution.
Iteration weights each error by the actual \(S_{i-1}\).
The terminal remainder \(S_N|F_N'|\) at the initial state
is bounded by \(S_N |(u_N)_2'|=O(1)\).
As \(\max\psi=1/2\), the output tail has derivative at most
\((1/2+o(1))K\) in absolute value throughout \([-d,d]\).
Integrating gives the claimed upper bound for the finite-bias optimum.

\section{A matching paid-clock construction}
Use alternating blocks of length \(k\).
A positive block sets the bit to one if all its signs are positive,
and otherwise leaves it unchanged. A negative block does the
reflected update. In each block the bit that cannot change uses
one state; the other bit uses two states to track whether its
unanimity challenge is still possible. The predetermined boundary
map restores the encoding for the next block, as part of the
last sign-conditioned transition; no extra input is observed.
Set \(a=((1+d)/2)^k\) and \(b=((1-d)/2)^k\).
For one positive-negative pair the contraction of the decision
probability in either world is \((1-a)(1-b)\);
the two constant terms differ by \(a-b\).
Starting at the same fixed bit, \(m\) pairs yield advantage
\[
 \frac{a-b}{a+b-ab}\left[1-((1-a)(1-b))^m\right].
\]
Choose \(k=\lfloor \log_2 n-3\log_2\log_2 n\rfloor\) and
\(m=\lfloor n/(2k)\rfloor\), with remaining slots ignored.
Then \(kd\to0\), \(m(a+b-ab)\to\infty\), and the ratio is
\((1+o(1))kd\). This attains the upper bound.
The theorem concerns this input distribution, state width,
and terminal decision; it does not assert a constant for
larger state spaces or additional observations.

\section{The critical crossover}
\begin{theorem}
If \(d_n>0\) and \(d_n\log_2 n\to\tau\in(0,\infty)\), then
\(A_n(d_n)\to\tanh\tau\). For each fixed finite \(T\), the
upper bound is \(\tanh(d\Lambda_n)+o_T(1)\) uniformly when
\(0<d\log_2 n\le T\), with \(\Lambda_n/\log_2 n\to1\).
The additive error is not a relative estimate near zero.
\end{theorem}
\subsection{Reduction to one deterministic ordered clock}\label{reduction-to-one-deterministic-ordered-clock}

The signed terminal objective is linear in a randomized program's presampled deterministic transitions and terminal bit; a maximizing deterministic choice exists. Complementing the terminal decision handles the absolute value. At any physical boundary let state atoms under the minus/plus hypotheses have masses \(u_i,v_i\). Nonempty atoms have positive masses in both worlds since \(d<1\); order them by likelihood \(v_i/u_i\). The next input multiplies this ratio by one of the two positive likelihood factors, with the + factor larger.

Fix a continuation after the next transition. If destination \(j\) has suffix-one probabilities \(h_j^-,h_j^+\), choosing this destination for an updated atom of masses \(U,V\) contributes \(U[(V/U)h_j^+-h_j^-]\). The maximum of these at most three lines partitions the likelihood axis into at most three ordered intervals; slopes are nondecreasing along the upper envelope. Choose deterministic ties consistently. Label its destinations in this order. Then the transition is nondecreasing in the current ordered state and in the input sign. Merged atoms have likelihood equal to the minus-mass-weighted average of the constituent likelihoods, hence their new ordering is the same. Empty states can be given monotone extensions; they do not contribute to either hypothesis. Starting with a maximizer, perform this replacement at each physical boundary with the suffix held fixed (relabeling it as needed). Each replacement preserves optimality and fixes the next ordered prefix. At the end the optimal terminal bit is a likelihood upper tail. This gives the exact finite-bias reduction, and the entire clock is compiled for the pair \(\pm d\) before any data are seen.

Use the forward nested-tail vector \(p=(0,L,U,1)\), with \(0\le L\le U\le1\) and fixed endpoints. Each slot has the exact alphabet

\[
 p_h^{\rm new}=r p_{i_h}+\theta p_{j_h},\quad
 r=(1-t)/2,\quad\theta=(1+t)/2,\qquad h=1,2,
\] \[
 0\le i_h\le j_h\le3,\quad i_1\le i_2,\quad j_1\le j_2.
\]

Conversely these inequalities encode two nested tails of an actual three-state transition. Terminal constants have zero advantage. We may therefore analyze either selected terminal tail of one ordered clock, uniformly in the clock. Nothing below asks the device to remember a tail probability, a conditional mixture, or a hypothesis.

\subsection{Exact backward path and uniform derivative estimates}\label{exact-backward-path-and-uniform-derivative-estimates}

We now derive the backward estimates, retaining the finite-bias constants. Start at the selected terminal tail and run the ordered affine rows backwards, from the terminal boundary toward the initial boundary. Labels 0 and 3 are absorbing anchors with values 0 and 1. The two live labels have deterministic live matrices \(D_-,D_+\), each with rows zero or unit rows, and

\[
 M_i(t)=rD_-+\theta D_+.
\]

Write \(a_i^0,a_i^1\) for the zero- and one-anchor transition columns. Then \(M_i\mathbf1+a_i^0+a_i^1=\mathbf1\). Delete slots with both live maps equal to the identity only in this analytic indexing (all original slots are still paid). The remaining count \(N\le n\). Zero remaining slots give zero advantage directly. Let \(w_0\) be the selected unit row and define

\[
 w_i=w_{i-1}M_i,\quad S_i=w_i\mathbf1,\quad
 u_i=w_i/S_i\ (S_i>0),\quad
 h_i^s=u_{i-1}a_i^s,\quad h_i=h_i^0+h_i^1.
\] \[
 S_i=S_{i-1}(1-h_i),\quad S_0=1.                 \tag{3.1}
\]

The quantities are functions of \(t\) for the same clock. Vanishing survival or anchor probabilities at an interior bias are structural whenever the conditioning exists (all finite coin strings have positive probabilities). Stop normalizing upon structural exhaustion. For each reached boundary let \(F_i(t)\) be the convex combination given by \(u_i\) of the two actual forward thresholds at that boundary. Exactly,

\[
 F_{i-1}(t)=(1-h_i)F_i(t)+h_i^1(t).                \tag{3.2}
\]

If \(h_i=1\), the right hand side is independent of the nonexistent earlier mixture and equals \(h_i^1\). The output probability is \(F_0(t)\).

\subsubsection{3.1 Wedge contraction}\label{wedge-contraction}

Put \(q=(1+d)/2\). An ordered deterministic live matrix has rank two only if it is the identity. At every retained slot, \(|\det M_i|\le q\): if exactly one branch is the identity, write \(M=xI+(1-x)D\) with \(\det D=0\), \(\operatorname{tr}D\le1\), so \(\det M\le x\le q\). If neither is identity, the mixed determinant has absolute value at most 2, so \(|\det M|\le 2r\theta\le1/2\). The omitted identity slots cannot affect a derivative.

Writing \(w_i=(x_i,y_i)\), set \(W_i=x_i y_i'-y_i x_i'\), primes denoting derivatives in the physical bias. With row wedge \(v\wedge z=v_1z_2-v_2z_1\),

\[
 W_i=(\det M_i)W_{i-1}+(w_{i-1}M_i)\wedge(w_{i-1}M_i'),\qquad
 (u_i)_2'=W_i/S_i^2.
\]

The inhomogeneity is bounded universally, as total live mass is at most one and the entries of \(M_i'\) are bounded. Since \(W_0=0\), \(|W_i|\le C\) uniformly when \(q\) is bounded away from one. Thus the piece of the normalized derivative due to active slots older than the last \(m\) has absolute value at most \(Cq^m/S_i^2\), including triangular or deterministic-row cases. To see this, propagate only the derivative from before those slots; its wedge is multiplied by the product of the determinants and the derivative of the incoming total mass cancels in the normalization. If the history is shorter, the old piece is absent.

\subsubsection{3.2 Recent conditional score}\label{recent-conditional-score}

At slot \(i\), set \(S=S_{i-1}>0\). Freeze the normalized mixture before the last \(m\) active slots of its backward history, or use the whole history if shorter. Let \(B\) be survival of that recent window and \(A\) be survival followed by absorption at the specified anchor on slot \(i\). Then \(h_i^s=A/B\), \(B\ge S\). A coin score is \(+1/(1+t)\) or \(-1/(1-t)\), with mean zero and variance \(1/(1-t^2)\). Hence

\[
 |A'|\le (m+1)A/(1-d),\qquad |B'|\le \sqrt{m/(1-d^2)}.
\]

The derivatives here are recent-only; the second estimate is Cauchy--Schwarz for the unconditioned zero-mean score. Adding the old contribution gives, for either anchor,

\[
 |(h_i^s)'|\le h_i^s\left[\frac{m+1}{1-d}+
                 \frac{\sqrt{m/(1-d^2)}}{S}\right]
                    +\frac{Cq^m}{S^2}.                 \tag{3.3}
\]

Bounding both log scores pointwise instead also gives the coarser estimate

\[
 |(h_i^s)'|\le \frac{2(m+1)}{1-d}h_i^s+
                    \frac{Cq^m}{S^2}.                  \tag{3.4}
\]

At structurally zero hazards the derivative is zero. The same recent/old split applied to a live mixture coordinate, with no final anchor slot, bounds its absolute derivative by \(2m/(1-d)+Cq^m/S_i^2\). These are estimates of parts of a derivative of one fixed program, not independently optimized clocks at different biases.

\subsection{Uniform finite-bias comparison of the two anchor hazards}\label{uniform-finite-bias-comparison-of-the-two-anchor-hazards}

Fix \(T<\infty\), assume \(0<dK\le T\); all estimates below are uniform in this range. Let

\[
 \epsilon=\eta=K^{-1/16},\qquad
 m=\lceil K+4\log_2 K\rceil,\qquad
 m_0=\lceil 10\log_2 K\rceil.
\]

For large \(n\), \(q\le3/4\) and \(q^m=2^{-m}(1+d)^m=O_T(n^{-1}K^{-4})\); likewise \(q^{m_0}=O_T(K^{-10})\). In contrast with the local regime of Theorem 1, the multiplicative factor \((1+d)^m\) need not converge to one; its boundedness is enough.

\textbf{Common prefix.} Let \(J\) be the first backward index for which \(\min_{|t|\le d}S_J(t)<\epsilon\), if such an index occurs; otherwise let \(J=N\) and declare no cut. Since survival is continuous before and at any structural reset, the minimum exists. Every processed slot \(1\le i\le J\) has \(S_{i-1}(t)\ge\epsilon\) throughout the bias interval. The last slot of the prefix may exhaust live mass. For each bias,

\[
 \sum_{i\le J}h_i(t)\le 1+\log(1/\epsilon).          \tag{4.1}
\]

Indeed \(S_{J-1}\ge\epsilon\) and \(h\le-\log(1-h)\) on earlier slots; the last hazard is at most one. This is a stronger unweighted count over a common good-survival region, rather than using the Section 4 entropy bound separately at each bias.

Define

\[
 \Lambda=\frac{m+1}{1-d}+\frac{\sqrt{m/(1-d^2)}}{\epsilon},
 \qquad R=\exp(2d\Lambda),\quad
 \beta=Cq^m/\epsilon^2,\qquad \delta=2d\beta R .
\] \[
 \Lambda=K(1+o_T(1)),\quad 1\le R\le C_T,\qquad n\delta=o_T(1).
\]

On the entire prefix (3.3) gives \(|(h_i^s)'|\le\Lambda h_i^s+\beta\). Integrating this \textbf{hazard} inequality in either direction by Gronwall, not the scalar output bound, yields for all \(t,t'\in[-d,d]\)

\[
 h_i^s(t)\le R h_i^s(t')+\delta.                     \tag{4.2}
\]

The reverse inequality follows by swapping the biases. Thus both anchor hazards have bounded relative changes, except for an additive error whose total over the paid clock vanishes. This is the sign-resolved comparison; no favorable sign of either individual hazard derivative is assumed.

\subsubsection{4.1 Large hazards are effectively common affine maps}\label{large-hazards-are-effectively-common-affine-maps}

Call a slot large if \(\max_{|t|\le d}h_i(t)>\eta\); otherwise it is small. Use the short window \(m_0\) in (3.4). For all prefix slots the derivative of either hazard is \(O_T(\log K)\), so any two biases differ by at most \(O_T(d\log K)\) per hazard. This is \(o(\eta)\), so every large slot has \(h_i(t)\ge\eta/2\) for every bias for sufficiently large \(n\). By (4.1) their number is at most \(2(1+\log(1/\epsilon))/\eta\). Consequently replacing both hazards in one world by their values in the other on all large slots costs, in total absolute hazard error,

\[
 E_{\rm large}=O_T(d\log K\,(1+\log(1/\epsilon))/\eta)=o_T(1). \tag{4.3}
\]

This includes the possible unit hazard (exact common reset after replacement). In particular we do not try to linearize a large discrete map or divide by its subsequent survival.

\subsubsection{4.2 Small hazards: exact ratio after clipping}\label{small-hazards-exact-ratio-after-clipping}

For any two selected biases, choose one as the reference, leave its hazards untouched, and clip each hazard at the other bias to the interval \([h^s_{\rm ref}/R,Rh^s_{\rm ref}]\). Equation (4.2) bounds each clipping error by \(\delta\). This includes reference zero. The combined clipped hazard is at most \(R\eta<1\); all modified coefficients are nonnegative and sum correctly with the residual live factor. Thus the modified two-world recurrence is a valid scalar affine recurrence for comparison (not a replacement physical experiment). Its total absolute hazard error on small slots is at most \(2n\delta\). Together with (4.3) this gives a uniform error \(E=o_T(1)\) for \emph{any} pair of biases on the common prefix. The maps are nonexpansive on \([0,1]\); modifying hazards changes the map at any input by at most the sum of absolute hazard errors.

\subsubsection{4.3 If survival vanishes in one bias, the other biases can be discarded too}\label{if-survival-vanishes-in-one-bias-the-other-biases-can-be-discarded-too}

This is needed to avoid a false inference from small survival at just one bias. If the cut is made, choose a minimizing \(t_*\) with \(S_J(t_*)<\epsilon\). Use that bias as reference, and compare to any other bias as in the preceding hazard comparison. On large slots modified and reference total hazards are equal. On small slots the modified total is at least \(h_{\rm ref}/R\), while \(h_{\rm ref}\le\eta\). Hence, with \(\gamma=(1-\eta)/R\),

\[
 1-\widetilde h\le(1-h_{\rm ref})^{\gamma}.
\]

For small hazards this follows from \(-\log(1-\widetilde h)\ge\widetilde h\ge h_{\rm ref}/R\ge\gamma[-\log(1-h_{\rm ref})]\); for large equal hazards it is immediate, including zero residual factor. Taking products and telescoping product errors (each factor in \([0,1]\)) gives

\[
 \sup_{|t|\le d} S_J(t)\le \epsilon^{\gamma}+E=o_T(1). \tag{4.4}
\]

Here \(\gamma\) is bounded below by a positive constant depending only on \(T\). Therefore replacing the unknown earlier scalar \(F_J(t)\) by the common value 0 changes the true output by at most \(S_J(t)\); at structural exhaustion it changes nothing. This proves the discard is legal even when the histories surviving in different biases differ greatly in conditional composition.

If no cut is made, start at the true fixed initial state. \(F_N(t)\) is the normalized mixture of the two fixed initial tail values (0 or 1). Its absolute derivative is \(O_T(\log K)\) by the last observation in Section 3.2 with window \(m_0\), using \(S_N\ge\epsilon\). Thus \(|F_N(d)-F_N(-d)|=O_T(d\log K)=o_T(1)\). Replacing both starting values by \(F_N(-d)\) makes at most this error in the output by nonexpansion. In either case we have a common diagonal starting pair.

\subsection{Finite two-world invariant (sharp rather than integrated scalar)}\label{finite-two-world-invariant-sharp-rather-than-integrated-scalar}

For an arbitrary \(R>1\) write

\[
 a=1/(R+1),\quad b=R/(R+1),\quad D=b-a=(R-1)/(R+1).
\]

Let the minus-world output probability be \(x\), and the plus-world probability \(y\). Define the concave graph

\[
 f_R(x)=\begin{cases}
 b(x/a)^{1/R},&0\le x\le a,\\
 1-a((1-x)/b)^R,&a\le x\le1.
 \end{cases}                                                  \tag{5.1}
\]

It is continuous with \(f_R(0)=0, f_R(1)=1\), and continuously differentiable on \((0,1)\), with \(f_R(a)=b\), \(f_R'(a)=1\). Each branch is concave, so \(f_R(x)\ge x\) and \(\max_x(f_R(x)-x)=D\). We prove that the subgraph \(y\le f_R(x)\) is invariant under arbitrary shared affine maps and under all continuous paired anchor flows whose individual anchor rates have ratio at most \(R\).

Consider the paired constant-rate flows (analytic time only)

\[
 \dot x=B_-(1-x)-A_- x,\qquad
 \dot y=B_+(1-y)-A_+ y,                                \tag{5.2}
\]

where the \(A\)'s are zero-anchor rates and \(B\)'s are one-anchor rates; all nonnegative and

\[
 A_-/R\le A_+\le R A_-,\qquad B_-/R\le B_+\le R B_- .
\]

Zero rates are allowed. At \(y=f_R(x)=f\),

\[
 \dot y-f_R'(x)\dot x
 \le B_-[R(1-f)-f_R'(x)(1-x)]
      +A_+[R f_R'(x)x-f].                             \tag{5.3}
\]

Both brackets are nonpositive because

\[
 \frac{R(1-f)}{1-x}\le f_R'(x)\le\frac{f}{Rx}.       \tag{5.4}
\]

Proof of (5.4): on the left branch the right inequality is equality; on the right branch the left inequality is equality. The other inequality on either branch is equivalent to \(f/(1-f)\ge R^2x/(1-x)\). To check this, the derivative of the difference of the two log odds (without the constant \(2\log R\)) on the left is

\[
 \frac{1}{R x(1-f)}-\frac{1}{x(1-x)}\le0,
\]

since \(R(1-f)-(1-x)\ge0\) there: it is zero at \(a\) and its derivative \(1-Rf'\le0\) because \(f'\ge1\). On the right that log odds difference has derivative \((Rx-f)/(x f(1-x))\ge0\); \(Rx-f=0\) at \(a\) and its derivative \(R-f'\ge0\) because \(f'\le1\). Thus the log odds difference has minimum at \(a\), where the odds ratio is precisely \(R^2\). This proves (5.4).

For interior \(x\), comparison is rigorous: the difference \(z=y-f_R(x)\) along (5.2) satisfies \(\dot z\le -(A_++B_+) z\) by the boundary inequality (5.3), since the \(y\) equation is affine. Solutions from interior \(x\) remain interior for finite time. The endpoints follow by continuity of the time-one map and of \(f_R\), approximating by interior subgraph points. Thus every such time-one map preserves the subgraph.

A shared affine map has the form \(g(z)=(1-h)z+h^1\) with anchor weights \(h^0,h^1\ge0\), \(h=h^0+h^1\le1\). Concavity gives \(g(f_R(x))\le f_R(g(x))\), by writing the map as the mixture of \(x,0,1\). Since \(g\) is nondecreasing, it also preserves the subgraph. This includes complete resets. The argument remains valid for \(R=1\) by using \(f_1(x)=x\).

This curved invariant is the essential new constraint on simultaneous pairs in the two actual bias worlds. The point \((a,b)\) is stationary for equal-strength alternating infinitesimal up/down controls with extreme opposing ratios. In particular it is not obtained by integrating a scalar derivative bound. For comparison, the local scalar \(\psi\) envelope integrates from a central starting slope to the symmetric upper gap \(1-\exp(1-e^\tau)\) (solve \(z'=z[1-\log(2z)]\) on the lower half, and reflect); this is generally weaker than \(\tanh\tau\). The new graph enforces both competing anchor directions on the same pair.

\subsection{Return to the physical finite clock}\label{return-to-the-physical-finite-clock}

Apply the preceding hazard comparison to the pair \(-d,+d\), reference \(-d\). Start at the common diagonal value justified in the common-prefix truncation and propagate (3.2) in actual forward order, namely slots \(J,J-1,\ldots,1\). Large slots, after comparison replacement, are shared affine maps and preserve the graph exactly.

On small slots view the clipped pair of affine maps as one Euler step for (5.2), with \(A_\pm=h_i^0(\pm d)\), \(B_\pm=h_i^1(\pm d)\) after the clipping. Each of the resulting two scalar equations is \(\dot z=b-hz\). Its time-one map sends \([0,1]\) into itself and differs from the Euler map \(z\mapsto z+b-hz\) by at most \(h^2/2\): the speed is bounded by \(h\), and the vector field has Lipschitz constant \(h\). Also both maps are nonexpansive. If \(h_i^{\rm ref}\) is the reference total hazard then the largest clipped total is at most \(R h_i^{\rm ref}\), with \(h_i^{\rm ref}\le\eta\). Therefore the sum of time-one replacement errors, in the pair sup norm, is bounded by

\[
 \frac{R^2}{2}\sum_{\rm small}(h_i^{\rm ref})^2
 \le \frac{R^2\eta}{2}(1+\log(1/\epsilon))=o_T(1).  \tag{6.1}
\]

We never infer the invariance of a finite large Euler step from a differential inequality. All large steps were dealt with exactly; all small step errors are summed using actual paid-clock survival. The ideal comparison pair stays in the subgraph by the invariant proof, even with arbitrary switches, both anchor signs, and arbitrary simultaneous live-row changes. Its final gap is at most \(D\). Nonexpansion and the error certificate (4.3)--(4.4), (6.1) imply that the real output pair differs from that ideal pair by \(o_T(1)\) in sup norm. Hence

\[
 F_0(d)-F_0(-d)\le \frac{R-1}{R+1}+o_T(1)
                 =\tanh(d\Lambda)+o_T(1).             \tag{6.2}
\]

For the deterministic ordered maximizer with terminal upper tail this difference is nonnegative; the finite-bias reduction proves (6.2) for the unrestricted optimal absolute advantage. No optimization over a separate clock in either hypothesis or at intermediate biases was used. With \(dK\to\tau\), the right hand side tends to \(\tanh\tau\).

\subsection{Legal attaining sequence at the critical scale}\label{legal-attaining-sequence-at-the-critical-scale}

We now check the unanimity benchmark directly at the critical scale. Let

\[
 k=\lfloor K-3\log_2 K\rfloor,\quad
 m_c=\lfloor n/(2k)\rfloor,\quad
 p=(1+d)/2,\ q_-=(1-d)/2,\quad A=p^k,\ B=q_-^k .
\]

Each cycle consists of a positive challenge of exactly \(k\) coins (set decision to 1 if all are +, else retain it), then a negative challenge of exactly \(k\) coins (set decision to 0 if all are -, else retain it). A challenge has three physical states: already-at-target, still-candidate from the opposite decision, failed from the opposite decision. At its first slot use the input and the current two-label decision to initialize those three statuses. During interior slots preserve target and failed; a candidate advances only on the required sign, else becomes failed. At its last slot output the target label exactly for the already-target branch or a successful candidate; otherwise output the opposite label. Relabel these statuses by the predetermined clock, with one unused state at block boundaries. Thus no input is used twice, there is no external decision bit during a block, and a challenge costs exactly \(k\) physical observations. Pad the unused suffix with identity slots and start at any fixed decision label.

In the plus world, one cycle maps the decision-one probability \(z\) to

\[
 z\mapsto (1-B)[A+(1-A)z].
\]

In the minus world swap \(A,B\). The two contractions are exactly equal, \(\rho=(1-A)(1-B)\); the constant terms differ by \(A-B\). From any common initial decision, the final advantage is therefore exactly

\[
 \frac{A-B}{A+B-AB}(1-\rho^{m_c}).                    \tag{7.1}
\]

When \(dK\to\tau\), \(kd\to\tau\), \(kd^2\to0\), and

\[
 A=2^{-k}e^{\tau+o(1)},\qquad B=2^{-k}e^{-\tau+o(1)}.
\]

Since \(2^{-k}\) is between \(K^3/n\) and \(2K^3/n\), \(m_c(A+B-AB)\) diverges at order \(K^2\), so the transient factor in (7.1) tends to one. The ratio in (7.1) tends to \((e^\tau-e^{-\tau})/(e^\tau+e^{-\tau})=\tanh\tau\). This construction is one common, fully charged clock, and the comparison with the converse matches the upper bound.

\section{A sharp four-state benchmark: reject any unanimous subblock}
\label{sec:fourstate}
The preceding three-state theorem is unrestricted. At larger
width the known logarithmic orders are different \cite{steinberger}.
We isolate a four-state class in which the exact leading coefficient
and the complete nonzero limiting response can be decided.
This separate result is not a converse for arbitrary four-state programs.

A challenge has a designated target bit, and its paid coins
are partitioned beforehand into nonempty consecutive groups.
In each group a predetermined sign is forbidden to occur
unanimously. The challenge sets the decision to its target
if no group is unanimous in its forbidden sign; it otherwise
leaves the existing decision unchanged. Targets, signs, sizes and
number of groups may vary, but never depend on the observed coins.
There is a fixed starting decision, any paid trailing slots can
be ignored, and only the last decision is reported.
Each challenge has a realization with four states: already at
target, challenge irrevocably rejected from the opposite
decision, current group still unanimous from the opposite decision,
and current group not unanimous from that decision.
At the group's final slot one incorporates that coin and either
rejects the challenge if it was unanimous, starts the next group
if it was not, or updates the decision at the final boundary.
The relabeling is fixed by the clock and requires no further coin
or persistent external decision bit. Group lengths one work by
combining the first and last updates on the same observed sign.
Initial and final handling also leave the already-target and
rejected branches absorbing within the challenge.

\begin{theorem}
Let \(B_n(d)\) be the optimal terminal total variation in this
four-state challenge class and set \(K=\log_2 n\),
\(c_4=(\ln 2)/4\). For every fixed finite \(T\), uniformly for
\(0<d K^2\le T\),
\[
 B_n(d)=\tanh(c_4 dK^2)+o_T(dK^2).
\]
In particular the class has sharp local coefficient \(c_4\) in
units \(d(\log_2 n)^2\), and for \(dK^2\to\tau>0\) it has
limiting advantage \(\tanh(c_4\tau)\).
The lower bound also holds for the unrestricted four-state
experiment; no matching unrestricted coefficient is asserted.
\end{theorem}

\begin{proof}
Use natural logarithms except in \(K\).
For one challenge of total length \(\ell=\sum_j k_j\), let
\(q_j(t)=((1+\sigma_j t)/2)^{k_j}\), where \(\sigma_j\) is
the forbidden sign of group \(j\). Write
\[
 h_j=-\ln(1-q_j),\quad H(t)=\sum_j h_j(t),\quad
 A(t)=e^{-H(t)}.
\]
Its success probability is exactly \(A(t)\). For \(|t|\le d\)
let \(b_*=-\ln((1+d)/2)\). There is an absolute \(C\)
such that
\[
 |H'|\le \frac{H}{1-d}
 \left[\frac{\ln(C\ell/H)}{b_*}+C\right].                 \tag{W4.1}
\]
Indeed \(q_j\le C e^{-b_*k_j}\) and \(h_j\le Cq_j\),
with constants uniform at large \(n\). Thus
\(\sum_j h_j e^{b_*k_j}\le C\ell\).
Using \(q/(1-q)\le-\ln(1-q)+Cq^2\) on a fixed compact
range \(0\le q\le q_{\max}<1\), and
\(\sup_{k\ge1}k((1+d)/2)^k\le C\), the
derivative magnitude is at most
\((1-d)^{-1}(\sum_j k_j h_j+C H)\).
Jensen's inequality with weights \(h_j/H\) proves (W4.1).
The bound does not require equal group sizes or aligned forbidden signs.

Let \(r=\sqrt K\). Call a challenge inactive for the comparison
if \(H(0)>\ln(n/\ell)+r\).
Whenever \(H\ge r/2\), (W4.1) gives
\(|(\ln H)'|\le C K\), uniformly in \(\ell\le n\).
Since \(d\le T/K^2\), integrating on this region gives two facts.
An inactive challenge satisfies
\(H(t)\ge\ln(n/\ell)+r/2\) throughout the bias interval:
starting high, it cannot reach \(r/2\), and the smallest
permissible starting value changes by only \(O_T(1)\)
even under relative decay \(e^{-C Kd}\).
For an active challenge at any point with \(H(t)\ge r\),
\(H(t)\le\ln(n/\ell)+r+O_T(1)\). In fact that
trajectory must remain above \(r/2\) on its way to zero
bias (doubling would require more than the available
bias interval), so the relative integration bound applies.

For each inactive challenge replace its two affine updates
by the single fair-bias update for the purpose of comparison
only. On these challenges
\[
 \sup_{|t|\le d}|A'(t)|\le
 CK\,(\ln(n/\ell)+r/2)e^{-\ln(n/\ell)-r/2}
 \le C K^2(\ell/n)e^{-r/2}.
\]
Here \(H e^{-H}\) decreases above one. The error of each
replacement is bounded by \(d\sup|A'|\) per world.
Every physical or comparison update is nonexpansive on
decision probabilities, so, since \(\sum\ell\le n\),
the total error is \(o_T(dK^2)\), including in the
relative local regime rather than just at fixed positive \(dK^2\).

For an active challenge use its exact positive effective rate
\[
 \lambda(t)=-\ln(1-A(t)).
\]
A one-target update is the time-one map for the corresponding
single-anchor scalar flow with rate \(\lambda(t)\):
this embeds the finite update exactly, not as a small Euler step.
We claim
\[
       \sup_{|t|\le d}|(\ln\lambda)'(t)|
                       \le (c_4+o_T(1))K^2.                \tag{W4.2}
\]
The factor multiplying \(|H'|\) in this derivative is
\(e^{-H}/[(1-e^{-H})(-\ln(1-e^{-H}))]\).
For \(H\ge r\) it is \(1+O(e^{-r})\); substitute (W4.1),
\(b_*=\ln2+O(d)\), and the active bound on \(H\).
The leading product satisfies
\[
 (\ln(n/\ell)+r+O_T(1))(\ln\ell+O(1))
 \le \tfrac14(\ln n)^2+O_T(K^{3/2}).
\]
After division by \(\ln2\) this yields \(c_4 K^2\) to leading
order. When \(1/2\le H<r\) the derivative factor is bounded and
(W4.1) gives \(O(Kr)=o(K^2)\). When \(H<1/2\) use
\(1-e^{-H}\ge cH\) and
\(-\ln(1-e^{-H})\ge-\ln H\); the derivative is at most
\(C(1+\ln(C\ell/H))/|\ln H|=O(K+1)\).
These estimates are uniform in the challenges, proving (W4.2).

In the two bias worlds every active rate and its reciprocal
are thus within ratio \(\mathcal R=\exp[2d(c_4+o_T(1))K^2]\).
The paired invariant graph of Section~6.4 applies to the
exact time-one maps, including either target direction and
arbitrary switches. The inactive comparison slots are shared
affine maps, also preserving that graph. Starting on the
diagonal, the terminal gap in either orientation is at most
\((\mathcal R-1)/(\mathcal R+1)\). Adding the
\(o_T(dK^2)\) comparison error gives the desired upper bound.
There is no optimized clock in the comparison for either world,
and no cost-free stage or stopping benefit.

For the matching construction, let \(k=\lfloor K/2\rfloor\),
\[
  \gamma=\ln(n/2^k)-6\ln K,\qquad
  L=\lfloor 2^k\gamma\rfloor .
\]
Each challenge uses \(L\) groups of \(k\) coins.
Repeat pairs consisting of a target-one challenge forbidding
unanimous minus and a target-zero challenge forbidding
unanimous plus, for \(m=\lfloor n/(2kL)\rfloor\) paid cycles.
In the plus world their respective probabilities are \(A,B\);
they swap in the minus world. The unbiased probability is
\(\exp[-\gamma+o(1)]\). Uniformly for \(dK^2\le T\),
differentiating the exact \(\ln A(t)\) on the bias interval
gives \(k\gamma(1+o_T(1))\), since \(k|t|=O_T(K^{-1})\);
hence \(A,B\asymp_T e^{-\gamma}\) and
\[
 \tfrac12\ln(A/B)=d k\gamma(1+o_T(1))
                        =d(c_4+o_T(1))K^2.
\]
Both \(A,B\to0\), while \(m(A+B-AB)\) diverges at order
\(K^4\) up to fixed factors depending on \(T\).
As in the exact two-direction update computation in
Section~6.6, the terminal gap is
\[
 \frac{A-B}{A+B-AB}\,[1-((1-A)(1-B))^m].
\]
The bracket tends to one uniformly, and the first factor is
\((1+o_T(1))\tanh(\tfrac12\ln(A/B))\). This approximation is
multiplicative even when \(dK^2\) tends to zero. The construction
therefore proves the asserted equality including the local scale.
\end{proof}

\section{Arbitrary survival engines in four-state challenges}
\label{sec:survivalengine}
The non-unanimity grouping assumption in Section~\ref{sec:fourstate} can be removed completely inside a specified much larger reset architecture. In each paid challenge the target label and duration are fixed by the clock. The opposite decision starts in one of two live states and can undergo \emph{arbitrary} known, time- and sign-dependent transitions between them, or go to a permanently rejected state. At the last transition acceptance is survival (either live state may be sent to rejection at that transition). The target is absorbing throughout the challenge. At the boundary the state is reset to the resulting decision label; the next target and duration are predetermined. No intermediate state or stopping information is retained across challenges. The device uses just four labels: two live, one rejected, and the already-target decision. It may implement a dependent survival test on the observations rather than independent groups. Call the optimum \(\widetilde B_n(d)\).

\begin{theorem}
For this arbitrary survival-engine architecture, for any fixed \(T<\infty\), uniformly when \(0<d(\log_2 n)^2\le T\),
\[
 \widetilde B_n(d)=\tanh\!\left(\frac{\ln 2}{4}d(\log_2n)^2\right)
            +o_T\!\left(d(\log_2 n)^2\right).
\]
Thus arbitrary stateful survival tests with two live states do not improve the sharp coefficient of the balanced grouping construction. This does not assert an unrestricted four-state converse: the irreversible-rejection, fixed-target and boundary-reset conditions are retained.
\end{theorem}

The key is a bound on the \emph{logarithmic survival derivative} of an arbitrary engine. A direct use of a determinant estimate divided by the total survival probability would lose the sharp constant on rare events. Instead we isolate the input slots near unusually high survival loss and bound their score once, conditioned on final survival. The remaining conditional estimates only involve windows of moderate loss.

\subsection{Live matrices and derivatives on a selected subset of input slots}
Write \(K=\log_2n\), \(q=(1+d)/2\), \(r_t=(1-t)/2\), \(\theta_t=(1+t)/2\). In a single challenge of paid length \(\ell\), the live matrices have the form
\[
 M_i(t)=r_tD_i^-+\theta_tD_i^+,
\]
where \(D_i^\pm\) are deterministic two-by-two matrices with each row zero or a unit row. Presampling stochastic tables independently of all inputs gives a mixture of deterministic programs; the oriented output difference is linear in that mixture. It suffices to bound deterministic clocks (no monotonicity of the live maps is needed). Remove only sign-independent full permutations from the analytic indexing, transferring their known relabeling to the successive matrices. Those slots are still paid, and their score contribution is zero. If both maps are different permutations, \(|\det M_i|=|t|\). If exactly one is a permutation relabel its columns to make it identity; the other matrix \(D\) is singular with trace at most one. Thus \(|\det(xI+(1-x)D)|\le x\le q\). If neither is a permutation, both are singular and the mixed determinant has magnitude at most \(2r_t\theta_t\le1/2\). Hence \(|\det M_i|\le q\) at every retained slot.

Let \(w_i=w_0M_1\cdots M_i,\ S_i=w_i\mathbf 1,\ H_i=-\ln S_i\), where \(w_0\) is a fixed unit row. Write \(H=H_N\) for terminal loss, \(N\le\ell\) retained slots, \(u_i=w_i/S_i\), \(b_i=S_i/S_{i-1}=1-h_i\), \(\alpha_i=-\ln b_i\). Then \(\sum_i\alpha_i=H\). All strings have strictly positive probability for \(|t|\le d<1\); terminal survival identically zero or one gives a shared identity or reset, otherwise all \(S_i>0\) and each \(b_i>0\).

At a fixed \(t\), for any subset \(G\) of slots define \(\partial_G\) to mean derivative with respect to the bias at only those slots, with the remaining laws fixed. The wedge identity for \(W_i=w_i\wedge\partial_Gw_i\) is
\[
 W_i=(\det M_i)W_{i-1}
   +(w_{i-1}M_i)\wedge (w_{i-1}\partial_G M_i).
\]
The forcing has uniformly bounded absolute size and is zero on unscored slots, hence \(|W_i|\le C\). For the older part of the conditional derivative, propagation from index \(j=i-m\) to \(i\) multiplies its wedge by the corresponding determinants:
\[
 |(\partial_G u_i)_{2,\mathrm{old}}|
 \le \frac{q^m|(\partial_Gu_j)_2|}{(S_i/S_j)^2},
 \qquad
 |(\partial_G u_i)_{2,\mathrm{old}}|\le C q^m/S_i^2 .
\]
The second inequality uses the unnormalized wedge. The recent part is a conditional covariance of a live bit with at most \(m\) independent centered coin scores, bounded in magnitude by \(2m/(1-d)\). Choosing \(m=\lceil 2H_i/|\ln q|\rceil+O(1)\), truncated at the beginning, gives the uniform auxiliary bound
\begin{equation}\label{amb-u}
 |(\partial_Gu_i)_2|\le C(1+H_i)
\end{equation}
for \emph{every} subset \(G\), without a lower bound on either conditional live coordinate.

For \(\partial_G\ln b_i\) split at a window start \(j<i\). The older part enters the normalized row at \(i-1\), then the final survival factor is a linear functional of that row divided by \(b_i\). By \eqref{amb-u}, its magnitude is bounded by
\begin{equation}\label{amb-old}
 \frac{C(1+H_j)q^{i-1-j}}{(S_i/S_j)^2},
\end{equation}
using \((S_{i-1}/S_j)^{-2}/b_i\le (S_i/S_j)^{-2}\). At the initial state the older derivative is zero.

For the recent part freeze the incoming normalized row at \(j\). Let \(A\) be survival through \(i\), \(B\) survival through \(i-1\), viewed as events in this window. Let \(Z\) be the sum of the scored coin likelihood derivatives; each summand is centered and bounded by \(1/(1-d)\), independently of the frozen incoming row. For any nonempty event \(J\) in the resulting experiment, Hoeffding's exponential bound and Jensen on the conditional law give
\[
 |\mathbb E[Z\mid J]|\le C\sqrt{m\ln(1/\Pr(J))}
\]
when this window contains at most \(m\) coins: indeed
\(\pm s\mathbb E[Z\mid J]\le \ln\mathbb E e^{\pm sZ}+\ln(1/\Pr(J))\)
and optimize over \(s>0\). We also have the pointwise score bound \(m/(1-d)\). Writing \(D=B\setminus A\), the exact log-derivative identities are
\begin{equation}\label{amb-recent}
 \partial_{\rm rec}\ln b_i
 =\mathbb E[Z\mid A]-\mathbb E[Z\mid B]
 =\frac{h_i}{b_i}(\mathbb E[Z\mid B]-\mathbb E[Z\mid D]).
\end{equation}
For structural \(h_i=0\) this derivative is zero and the second identity need not condition on \(D\).

\subsection{Sharp logarithmic survival estimate by trimming loss windows}
Fix one bias \(t\), and suppose \(H\le C_0K\) for fixed \(C_0\) (take \(C_0=10\)). Put \(R_0=K^{1/4}\), \(\eta=K^{-1/8}\) and use lengths
\[
 m=\left\lceil\frac{\ln\ell+2R_0+12\ln K+2}{|\ln q|}\right\rceil,\qquad
 M=\left\lceil\frac{\ln\ell+2C_0 K+12\ln K+2}{|\ln q|}\right\rceil .
\]
Then \(M=O(K)\), and \(m=\log_2\ell+o_T(K)\) uniformly. Declare a window of the preceding \(M\) retained slots including \(i\) (truncated at the beginning) heavy when its sum of \(\alpha\)'s exceeds \(R_0\). Mark all slots in the union of heavy windows. A maximal disjoint collection of heavy windows has at most \(H/R_0\) members; every heavy window intersects one of them and has length at most \(M\), hence their union has size at most \(3MH/R_0\). This is a partition at the point \(t\) where we compute the derivative, not an input-dependent choice made by the observer.

The part of \(H'(t)\) attributable to marked slots has magnitude at most \(3MH/[R_0(1-d)]\): it is minus the conditional expectation of the sum of their scores given terminal survival. Thus the potentially jamming history portions are charged \emph{once} with no inverse-survival loss, costing \(o(HK)\).

For the rest let \(G\) be precisely the unmarked slots. At a heavy \(i\) use the full preceding \(M\) window. Every recent slot is marked, so only \eqref{amb-old} contributes, and this is at most \(C K^{-11}/\ell\), since \(H\le C_0K\). At a nonheavy \(i\) use its last \(m\) slots: the loss there is at most \(R_0\), and \eqref{amb-old} costs the same \(C K^{-11}/\ell\) by choice of \(m\). Windows truncated at the beginning have zero older contribution. Summed over all slots these costs give \(O(K^{-11})\).

At a nonheavy slot both \(A\) and \(B\) in \eqref{amb-recent} have probability at least \(e^{-R_0}\) from the actual frozen starting mixture. If \(h_i\le\eta\), use the conditional bound on \(B\), pointwise bound on \(D\) and \(h_i/b_i\le(1+O(\eta))\alpha_i\):
\[
 |\partial_{\rm rec}\ln b_i|
 \le \alpha_i(1+O(\eta))
                \big[m/(1-d)+C\sqrt{mR_0}\big]
 \le \alpha_i[\log_2\ell+o_T(K)] .
\]
For \(h_i>\eta\), apply the difference-of-means formula in \eqref{amb-recent} to \(A,B\) instead. Each costs at most \(C\sqrt{mR_0}\) and there are at most \(H/\eta\) such slots. The summed cost \(O(H\sqrt{KR_0}/\eta)=O(HK^{3/4})\) is \(o(HK)\). Restoring the marked derivative and using \(\sum\alpha_i=H\) proves
\begin{equation}\label{amb-main}
 |H'(t)|\le H[\log_2\ell+o_T(K)]+O_T(K^{-11})
 \qquad (H\le C_0 K).
\end{equation}
The remainder inside the bracket is uniformly \(o(K)\) in all paid challenge lengths.

For tiny \(H<1/2\), we also require a multiplicative estimate. Score all slots and take window length
\[
 m'=\left\lceil
 \frac{\ln(\ell/H)+2H+12\ln K+2}{|\ln q|}
 \right\rceil
\]
truncated at the beginning. The older bounds now sum to \(O(H K^{-12}(1+H))\); all \(h_i<1/2\). The bounded recent score in \eqref{amb-recent} yields a contribution at most \(C\alpha_i m'\). Thus
\begin{equation}\label{amb-small}
 |H'|\le C H[1+\ln\ell+|\ln H|+\ln K]\qquad(0<H<1/2).
\end{equation}
In particular the additive old-bound term in \eqref{amb-main} never has to be divided by an arbitrarily small \(H\).

\subsection{From one engine to the sharp four-state terminal curve}
Declare a challenge inactive if \(H(0)>\ln(n/\ell)+R_0\). Equation \eqref{amb-main} gives \(|H'|\le C K^2\) whenever \(H\le C_0K\). For active challenges, a first-exit argument on \(|t|\le d\le T/K^2\) shows that
\(H(t)\le H(0)+O_T(1)\), since their initial values are \(\le\ln n+R_0\) and cannot reach \(C_0 K\) in that interval. For inactive challenges in the region \(H\le C_0 K\) the same argument (or first entrance at \(C_0K\)) yields \(H(t)\ge\ln(n/\ell)+R_0-O_T(1)\). If instead \(H>C_0 K\), direct conditional terminal-score bounding gives \(|S'|\le \ell e^{-C_0 K}/(1-d)\). Together these show for all inactive challenges
\[
 \sup_{|t|\le d}|S'(t)|\le C_T K^2(\ell/n)e^{-R_0/2}.
\]
Replacing their updates in the comparison by the shared fair-bias affine updates costs \(o_T(dK^2)\) in total because the actual paid lengths sum to at most \(n\), and all these scalar maps are nonexpansive.

For active challenges, embed each exact target update using rate
\(\lambda(t)=-\ln(1-e^{-H(t)})\). The multiplicative rate derivative is
\[
 |(\ln\lambda)'|=|H'|\,
 \frac{e^{-H}}{(1-e^{-H})(-\ln(1-e^{-H}))}.
\]
For \(H\ge R_0\), the factor is \(1+O(e^{-R_0})\), so
\[
 |(\ln\lambda)'|
 \le [\ln(n/\ell)+R_0+O_T(1)]\log_2\ell+o_T(K^2)
 \le \frac{\ln2}{4} K^2+o_T(K^2).
\]
For \(1/2\le H<R_0\) it is bounded and \eqref{amb-main} gives \(O(KR_0)\); for \(H<1/2\) it is at most \(C/(H|\ln H|)\) and \eqref{amb-small} gives \(O(K+1)\). Thus every active engine has rate ratio in either orientation between the two worlds at most \(\exp(2(c_4+o_T(1))dK^2)\) with \(c_4=\ln2/4\). Both absorbing identities and resets are common affine maps and preserve the same subgraph invariant of Section~6.4. Each actual target update is its exact time-one flow, so no Euler error is introduced. This invariant bounds the terminal gap by \(\tanh((c_4+o_T(1))dK^2)+o_T(dK^2)\). Section~\ref{sec:fourstate}'s legal balanced construction is inside this enlarged class and proves equality, including the multiplicative local regime. The associated exact finite checks enumerate all determinant pairs and verify wedge/conditional-score identities and the loss-window counting inequality on independent finite clocks; the asymptotic bound itself is the analytic argument above.

A distinct question outside the present scope is genuinely unrestricted four-state discrimination, including cases that do not have a permanently rejected state or a common decision reset. The present theorem rules out improving the constant merely by replacing the non-unanimity groups with a more sophisticated history-dependent survival engine. It neither reduces all four-state clocks to this architecture nor assumes they can be so reduced.

\section{Arbitrary three-state challenge tests without irreversible rejection}
\label{sec:arbitrarytest}
We now remove a further architectural restriction from
Section~\ref{sec:survivalengine}: failed intermediate
outcomes no longer have to be irreversibly rejected. A challenge
of known duration $\ell$ again has a fixed target decision,
with that decision stored in a separate fourth absorbing label.
Starting from the other decision, however, the device may run
\emph{any} three-state time- and sign-dependent test on the
$\ell$ paid coins, with arbitrary terminal bit. Only at the
boundary is the challenge bit used to set the target or retain
the opposite decision, and the memory reset to the resulting
decision encoding. The three test labels are distinct from
the protected target until the boundary. This includes
recovery from earlier failed prefixes and arbitrary cycling,
not merely two-live-state survival engines. We allow private
randomization as in the earlier sections; the clock and
challenge boundaries are not data-dependent.

\begin{theorem}[Arbitrary internal tests]
For this larger four-state class, if $K=\log_2 n$, then for
each fixed $T<\infty$, uniformly for $0<dK^2\le T$,
\[
 A^{\rm test}_n(d)=\tanh\!\left(\frac{\ln2}{4}dK^2\right)
                       +o_T(dK^2).
\]
Thus irreversible rejection within the test is not responsible
for the sharp coefficient. Neither a protected target label
nor the reset restriction is removed.
\end{theorem}

\paragraph{Rare event sensitivity for any three-state test.}
We first show a quantitative upgrade of the three-state
absolute sensitivity result. Let $p(t)$ be the probability of
acceptance of any three-state test of $\ell\le n$ coins,
with fixed initial state and terminal bit. For all $|t|\le d$,
\begin{equation}\label{raretest}
 |p'(t)|\le A_\ell p(t)\ln(1/p(t))+B_Kp(t)+b_n,
\end{equation}
where $A_\ell=\log_2(\ell+1)+o_T(K)$ uniformly,
$B_K=O_T(K)$ and $b_n=4n e^{-40K}$;
take the continuous endpoint values. The same bound holds
for $1-p$ in place of $p$. All constants can be enlarged
for finitely many small $n$. The additive error matters
for extremely rare probabilities and will not be divided by
them without a cutoff.

First consider the ordered backward representation of
Section 2, with two live indices and absorbing anchors.
After the last slot append a deterministic, sign-independent
anchor map implementing the terminal tail. This is a
notational step with no coin and no extra cost.
Let $S_{i-1}$ denote survival to slot $i$, $H_{i-1}=-\ln
S_{i-1}$, and $h_i^1$ the conditional probability of reaching
anchor one at that slot. Write $a_i=S_{i-1}h_i^1$,
so $p=\sum_i a_i$. All anchor masses are nonnegative,
and surviving mass is decreasing. In particular
\[
 \sum_{i:H_{i-1}>v} a_i\le \min(p,e^{-v}),\qquad
 \sum_i a_i H_{i-1}\le p(\ln(1/p)+1).
 \tag{A.1}
\]
The first bound follows because every exit in that tail
starts after the first crossing of the stated survival level.
The second is its integral in $v\ge0$. Slots of structural
zero mass contribute zero. Entropy of the normalized exit
masses also gives
$\sum_i a_i\ln(1/a_i)\le p\ln((\ell+1)/p)$.

Apply the sharp logarithmic survival bound
\eqref{amb-main} to each actual prefix, with the fixed
cutoff constant $C_0=40$ in its proof. Its lengths are
bounded by $\ell$; for $H_{i-1}\le40K$ it gives
\[
 |S_{i-1}'/S_{i-1}|
 \le H_{i-1}[\log_2(\ell+1)+o_T(K)]+O_T(K^{-11}).
\]
For $H_{i-1}>40K$ the direct conditional score is
bounded by $2\ell$, and the corresponding sum of $a_i$
is at most $e^{-40K}$ by (A.1). The coarse anchor
derivative from Section 3 (valid for each marked hazard)
bounds
$S_{i-1}|(h_i^1)'|\le C a_i[1+\ln(1/(S_{i-1}^2h_i^1))]$.
This also covers the sign-independent terminal map since
its probabilities are functions of the same conditional
live row and its derivative has no extra input score.
The expression in the logarithm is $H_{i-1}+\ln(1/a_i)$.
Summing the derivative of $p=\sum_i S_{i-1}h_i^1$,
using (A.1) and exit entropy, proves (\ref{raretest})
for ordered tests. Terms $O(p\ln(1/p))$ are absorbed in
$A_\ell$ and terms $O_T(Kp)$ in $B_K$.
In particular we have not used a uniform lower bound
on a survival coordinate or a rare terminal probability.

\paragraph{Ordering a derivative objective.}
One cannot simply assume that an arbitrary test maximizing
a logarithmic derivative is ordered. Fix $t$ and any
real $\lambda$, and maximize the linearized objective
$p'(t)-\lambda p(t)$ over deterministic three-state
programs. There is a finite maximizer. At a boundary
let $U$ denote the mass of an incoming state-sign atom
and $V$ its bias derivative. For each suffix destination
$j$ write $f_j,f_j'$ for suffix acceptance and derivative.
Allocating that atom to $j$ contributes
\[
 V f_j+U(f_j'-\lambda f_j).
\]
For $U>0$ the best destination therefore maximizes
a line in the score $V/U$. Incoming state scores are
ordered, and adding a sign adds the centered likelihood
score $x/(1+tx)$, increasing in $x=\pm1$.
Choose maximizers along the upper envelope of the three
lines, in order of increasing slope; equal slopes and
ties can be resolved consistently. Grouping preserves
the order of the scores, since a grouped score is the
mass-weighted average of its atoms. Unreachable states
can be extended monotonically. Iterating from the first
slot yields an ordered maximizer, as rerouting at each
slot with the remaining suffix fixed cannot lower
the objective. At the terminal boundary accept exactly
those state scores at least $\lambda$, an upper tail.
For $-p'(t)-\lambda p(t)$ use negated scores and reverse
sign ordering; the backward proof remains valid since
the determinant and absolute derivative bounds depend
only on the minimum coin probabilities.
This is an ordering argument for a linear objective,
not a differentiation of the optimized program.

For a fixed $t$, define the concave function
$g(z)=A_\ell z\ln(1/z)+B_K z+b_n$ on $[0,1]$.
It is nonnegative and the ordered bound holds globally,
including endpoints. For any arbitrary deterministic
test with $p(t)=z\in(0,1)$, take the tangent slope
$\lambda=g'(z)$. The ordered maximizer of
$\pm p'-\lambda p$ has value at most
$\max_{0\le w\le1}(g(w)-\lambda w)=g(z)-\lambda z$.
Thus the arbitrary test also satisfies
$\pm p'\le g(z)$.
At $z=0,1$ the derivative vanishes because every finite
input word has positive probability in the interior
bias interval. For randomized tests, pre-sample all
private coins to get a mixture of deterministic tests;
triangle inequality and concavity of $g$ give the same
bound after mixing. Complementing the terminal bit
proves the claim for $1-p$ without any assumption
on the orientation of the actual challenge.

\paragraph{Sharp rate envelope for the larger reset class.}
Each boundary update has the exact scalar contraction
toward its fixed target with probability $p(t)$.
Its flow rate is $\lambda(t)=-\ln(1-p(t))$.
Structural identities and resets are shared and may
be kept unchanged. Use $R_0=K^{1/4}$.
For a nonstructural challenge declare it rare-inactive
if $-\ln p(0)>\ln(n/\ell)+R_0$.
Declare it near-certain-inactive if
$-\ln(1-p(0))>8K$.
In either case replace its two-world updates by the
same fair-bias scalar update for the comparison only.
We detail the error budget, including randomized tests.

For $H=-\ln p\le10K$, (\ref{raretest}) gives
$|H'|\le A_\ell H+B_K+b_ne^{10K}=O_T(K^2)$.
The same bound holds with $H=-\ln(1-p)$.
Thus on the interval $[-d,d]$ a challenge with
$H(0)\le\ln(n/\ell)+R_0$ cannot cross $10K$
and has $H(t)\le H(0)+O_T(1)$.
A rare-inactive challenge cannot reach
$H(t)<\ln(n/\ell)+R_0-O_T(1)$, by the last
crossing of the upper threshold if it starts outside
$10K$. For $H\le10K$ use (\ref{raretest}) to get
$|p'|\le C_T K^2(\ell/n)e^{-R_0/2}$ there.
For $H>10K$ the direct score gives
$|p'|\le2\ell e^{-10K}$ (also valid for randomized
tests by presampling); this is smaller than the same
bound for large $n$. In near-certain-inactive
challenges the complementary $H$ stays above $7K$
by the identical crossing argument, so
$|p'|\le2\ell e^{-7K}$.
Total paid lengths are at most $n$. Integrating these
bounds over bias distance at most $d$ and telescoping
nonexpansive scalar maps, the total replacement error is
$o_T(dK^2)$, in either world, even as $dK^2\to0$.

For a retained challenge both $H=-\ln p$ and
$H_q=-\ln(1-p)$ are at most $10K$ throughout
the interval by the same first-crossing bound; in
particular the additive error in (\ref{raretest})
remains negligible relative to the probabilities.
When $H\ge R_0$, the conversion from $|H'|$ to
$| (\ln\lambda)'|$ multiplies by
$p/[(1-p)(-\ln(1-p))]=1+O(e^{-R_0})$.
The retained length criterion gives
\[
 |(\ln\lambda)'|
 \le [\ln(n/\ell)+R_0+O_T(1)]
                   [\log_2(\ell+1)+o_T(K)]
                   +O_T(K)+o_T(K^2)
 \le (\ln 2)K^2/4+o_T(K^2).
\]
The last step is the maximum of the quadratic
$\ln(n/\ell)\log_2\ell$ under $1\le\ell\le n$;
using $\ell+1$ instead changes it only by $O(K)$.
For $1/2\le H<R_0$ the conversion factor is
bounded, so the bound is $O_T(KR_0)=o_T(K^2)$.
If $H<1/2$, use the complementary bound directly:
$|(\ln\lambda)'|=|(1-p)'|/[(1-p)H_q]
\le A_\ell+B_K/H_q+b_ne^{10K}/H_q=O_T(K)$,
as $H_q$ is bounded away from zero.
All retained rate ratios in either orientation are
therefore at most
$\exp[2(c_4+o_T(1))dK^2]$, where $c_4=\ln2/4$.
The exact paired scalar invariant from Section 6.4
applies: all shared affine updates preserve its concave
subgraph, and target updates are exact time-one flows
of the stated rates. Hence it bounds the two-world
difference by $\tanh((c_4+o_T(1))dK^2)$, with the
additional replacement error already controlled.
The earlier balanced group construction is still legal
inside the larger test class, and attains the lower
curve to the same relative accuracy. This proves the
theorem.

The new rare-event bound applies to every three-state
finite-clock terminal test, including nonmonotone programs.
The sharp four-state result uses it only when a fourth
label is protected until the challenge boundary. Early
entry into that label from the test, with all three other
labels still reusable, or retention of additional
information across boundaries, requires a different
argument. Unrestricted four-state clocks are outside the scope of this manuscript.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}